\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathpazo}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A central Goldbach criterion for twin primes},pdfauthor={Rui Hao},
 pdfsubject={Number theory},pdfkeywords={Twin primes, Goldbach decompositions, congruences, prime pairs}}
\definecolor{ink}{HTML}{173C4B}
\definecolor{accent}{HTML}{22615F}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-2.4ex plus -.5ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-1.9ex plus -.3ex minus -.2ex}{.65ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt}{4pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem*{thm}{Theorem}

\newcommand{\topic}[1]{\par\smallskip\textbf{#1.}\enspace}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\PP}{\mathbb P}

\newcommand{\tw}{\mathrm{TW}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/pdf/#1}{arXiv:#1}}
\newcommand{\code}[1]{{\small\fontencoding{OT1}\fontfamily{cmtt}\selectfont #1}}
\begin{document}
\thispagestyle{plain}
{\color{accent}\small\textsc{Number theory}\hfill December 28, 2026\par}
\vspace{6pt}
{\color{ink}\LARGE\bfseries A central Goldbach criterion for twin primes\par}
\vspace{4pt}
{\large Rui Hao\par}
\vspace{4pt}
{\color{accent}\hrule height .65pt}
\vspace{5pt}
\begingroup\small
\textbf{Abstract.} Let \(D\ge8\) be an integer and \(M_D=\lcm(1,\ldots,D)\).
For a composite center \(m\equiv1\pmod{M_D}\), suppose \(m-h,m+h\)
are primes greater than \(D\), where \(1<h<D^2\) is integral.
Then \(h-1,h+1\) are twin primes greater than \(D\).
In this window the local condition \(\gcd(h^2-1,M_D)=1\) is exactly
the twin prime condition at the offset with lower prime greater than
\(D\). Such Goldbach decompositions for arbitrarily large \(D\)
would imply infinitely many twin primes. Their existence for
arbitrarily large \(D\) remains open.\par
\par
\endgroup
\section*{The local criterion}
Let \(D\ge8\) be an integer, \(M=M_D=\lcm(1,\ldots,D)\),
and let the offset \(h\) be an integer with \(1<h<D^2\). A center is an
integer \(m=1+kM\) with \(k\ge1\). Consider the decomposition
\(2m=(m-h)+(m+h)\). Write \(\PP\) for the primes and
\(\tw\) for the assertion that infinitely many primes \(p\) have \(p+2\)
prime. Put
\[
 T_D=\{h\in\mathbb Z:1<h<D^2,\ \gcd(h^2-1,M)=1\}.
\]
\begin{thm}[Local criterion]
For every \(h\) in the window,
\[
 h\in T_D\quad\Longleftrightarrow\quad
 h-1,h+1\in\PP\quad\text{and}\quad h-1>D.                    \tag{1}
\]
In particular, if a composite center has \(m-h,m+h\in\PP\) both
exceeding \(D\), then \(h\in T_D\). Existence of such decompositions
for arbitrarily large \(D\) implies \(\tw\). Nonemptiness of \(T_D\) for
arbitrarily large \(D\) is equivalent to \(\tw\).
\end{thm}
\begin{proof}
For each positive integer \(d\le D\), divisibility of \(m-1\) by \(d\)
gives
\[
 d\mid m-h\ \Longleftrightarrow\ d\mid h-1,\qquad
 d\mid m+h\ \Longleftrightarrow\ d\mid h+1.                 \tag{2}
\]
Thus if both summands have no prime divisor at most \(D\), neither
does \(h^2-1\). Conversely (2) gives the same absence of small prime
divisors in both summands from \(h\in T_D\). Thus these two local
conditions are equivalent.
Reduction modulo \(2\) and \(3\) forces \(6\mid h\), excluding in particular
\(h=2\). Consequently \(1<h-1<h+1\le D^2\). Any composite integer
in this range has a prime factor at most \(D\), and a prime at most
\(D\) divides itself. This proves the forward direction of (1).
The converse follows from the prime divisors of \(M\).

An unbounded sequence of admissible \(D\)'s gives unbounded lower
twin primes \(h-1>D\). Conversely, given a sufficiently large twin
pair \(h-1,h+1\), take \(D=\lfloor\sqrt h\rfloor+1\). Then
\(D<h-1\) and \(D^2/2<h<D^2\), since \(D^2\le h+2\sqrt h+1<2h\).
These \(D\)'s are unbounded as the pairs grow.
\end{proof}

Only one witness is needed at each of an unbounded set of \(D\)'s.
For these witnesses unboundedness of \(h\) and of \(D\) are equivalent
by \(D<h-1<h<D^2\). Growth of \(m\) alone gives no such conclusion.
The converse from \(\tw\) to two prime summands at the prescribed
centers remains open.

\clearpage
\section*{Two centers and the role of the window}
At \(D=8\), \(M=840\) and \(m=841=29^2\), the offset \(12\) gives
\(829+853=1682\). For the same \(D\), \(m=8401=31\cdot271\) gives
\(16802=8263+8539\), but no prime decomposition in the window.
Indeed, testing multiples of \(6\) gives \(T_8=\{12,18,30,42,60\}\).
The respective obstructions are
\[
47\mid m+12,\quad 83\mid m-18,\quad 11\mid m-30,\quad
13\mid m-42,\quad 19\mid m-60 .
\]
Ordinary Goldbach existence places no such bound on \(h\).

There is a separate issue at the square bound. For \(D=12\),
\(m=443521=1+16M_{12}\) is divisible by \(13\).
At \(h=168\) the two summands \(443353,443689\) are prime, but
\(h+1=13^2\). This lies outside the window, since \(168>12^2\).
Here and in the preceding examples, primality can be checked by
trial division through the square root.

\topic{Relation to earlier work}
Coppola and Laporta~\cite[p.~246]{CL} obtained prime summands
within \(m^{5/8+\varepsilon}\) of \(m\) for almost all \(2m\),
for each \(\varepsilon>0\). Pandey~\cite[Conjecture~1 and
Proposition~1]{Pandey} deduced infinitely many twins from a positive
lower density of even numbers with a representation in which a
summand belongs to a twin pair. Here the pair is centered at the
half-difference \(h\). Neither summand needs to have a twin.
The distinctive feature is the use of the progression \(1\bmod M_D\)
together with the square window to make a local test exact.

\topic{Formal verification}
The Lean~4.19.0 development \code{TWThreeSteps.lean} verifies the
divisibility identities, the local criterion and the implication
from unbounded witnesses to infinitely many twins. Its local converse
uses \(h=p+1,\ D=p-1\) for a sufficiently large lower twin prime
\(p\). The archived run exited with code zero and audited 43 public
theorems across the development without proof placeholders or
user-declared axioms. The finite computations do not establish the
existence of an unbounded family of prime decompositions.
The shared Lean code, Python checks and run logs are in \code{anc/} in the source archive.

\begingroup\small
\section*{Contributions and disclosure}
\topic{Author contribution}
Rui Hao directed the research. His initial proposal was to relate addition of primes to multiplication through exponentials and logarithms and to explore an algebraic tower. He then identified the existence of special central Goldbach decompositions implying infinitely many twin primes as a problem to study directly. The proof here uses divisibility.

\topic{AI assistance and human review}
OpenAI's ChatGPT and Codex assisted in developing the specific congruence and proof, checking the examples and references, writing the verification code and drafting the text. The text was primarily generated by AI. Rui Hao has checked and understood parts of the argument. He has not independently verified every proof. He has authorized public posting of this version on Hexagon.

\topic{Distribution terms}
The \href{https://hexagonmath.org/licenses/nonexclusive-distrib-no-ai-training/1.0/}{HEX NOAI 1.0} license permits perpetual, non-exclusive distribution by Hexagon. It grants no permission to train or fine-tune AI or machine-learning models, including for commercial use.
\endgroup

\end{document}